\documentclass[11pt,reqno]{amsart}
\usepackage{lmodern}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{0000FF}
\definecolor{citeink}{HTML}{FF0000}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=citeink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Qiyue Tang},pdftitle={Arithmetic Tensor Geometry and Cluster Algebras (I): Another Proof of Sign-Coherence for c-Vectors}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\tr}{\mathsf T}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title[Arithmetic Tensor Geometry and Cluster Algebras (I)]{%
Arithmetic Tensor Geometry and Cluster Algebras (I)\\[-1pt]
\texorpdfstring{\textemdash{} Another Proof of Sign-Coherence for \(c\)-Vectors}{--- Another Proof of Sign-Coherence for c-Vectors}}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{December 17, 2026}
\begin{document}
\raggedbottom
\begin{abstract}
We give another proof of sign-coherence for \(c\)-vectors of skew-symmetrizable cluster algebras using Poisson brackets, Gauss initial forms, and tropical duality.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Fomin and Zelevinsky introduced cluster algebras to study total positivity
and canonical bases \cite{FZI}. A seed comprises algebraically independent
coordinates and an exchange matrix. Mutation replaces one coordinate by
the sum of two monomials divided by that coordinate. The Laurent phenomenon
\cite[Theorem~3.1]{FZI} asserts that each cluster variable is a Laurent
polynomial in the coordinates of any seed.

The separation formulas express cluster variables with arbitrary
coefficients in terms of the principal-coefficient pattern
\cite[Theorem~3.7 and Corollary~6.3]{FZ}.
Let \(B\) be an integer \(n\times n\) matrix that is skew-symmetrizable:
there is a positive diagonal matrix \(D\) such that \(DB\) is skew-symmetric.
The principal-coefficient pattern starts from the extended exchange matrix
\(\binom{B}{I_n}\), where \(I_n\) is the identity. After matrix mutation
along a finite sequence of directions, the bottom block is denoted by
\(C\); its columns are the \(c\)-vectors. The column for a given mutation
direction is the difference of the frozen exponent vectors in the two
exchange monomials. A vector is sign-coherent if it has no entries of
opposite sign.

\begin{conjecture}[Fomin--Zelevinsky]\label{conj:sign}
For any skew-symmetrizable integer exchange matrix, each \(c\)-vector
of its principal-coefficient pattern is nonzero and sign-coherent.
\end{conjecture}

The original formulation in \emph{Cluster Algebras IV}, circulated in
2006 and published in 2007, asks that each \(F\)-polynomial have constant
term one \cite[Conjecture~5.4]{FZ}. An \(F\)-polynomial is obtained by
setting the initial mutable coordinates to one in a cluster variable
with principal coefficients. Fomin and Zelevinsky identified the
equivalence with column sign-coherence in the proof of
\cite[Proposition~5.6]{FZ}. In the exchange relation, a column is
nonzero and sign-coherent precisely when exactly one of the two coefficient
monomials is one. Their Corollary~10.10 verifies the conjecture on the bipartite
belt, where groups of commuting mutations alternate between the two
parts of a bipartite seed.

Several approaches established parts of the conjecture before the general
proof. In 2007 Fu and Keller gave a quiver Grassmannian formula for
\(F\)-polynomials in the presence of a suitable \(2\)-Calabi--Yau
categorification \cite[Theorem~6.5]{FK}. Its constant term comes from
the zero submodule.

In 2008 Schiffler obtained the same constant-term conclusion
for unpunctured marked surfaces using expansions over paths relative
to a triangulation \cite[Theorem~6.2]{Schiffler}. In 2009 Derksen, Weyman and
Zelevinsky then proved the full skew-symmetric case, without requiring
the initial exchange matrix to be acyclic. They used decorated
representations of quivers with potentials to express \(F\)-polynomials
as generating functions of Euler characteristics of quiver Grassmannians
\cite[Theorem~1.7]{DWZ}. Nagao used Donaldson--Thomas theory to obtain the constant-term
formula for sequences along which the principally framed quiver with
potential is successively \(f\)-mutatable
\cite[Section~8.1 and Theorem~8.8]{Nagao}. Plamondon obtained another
proof in the skew-symmetric case via generalized cluster categories
\cite[Theorem~3.13]{Plamondon}. Demonet proved the
constant-term assertion for exchange matrices realized by suitable
nondegenerate group species with potential and abelian vertex groups,
including the acyclic case \cite[Section~11 and Proposition~11.1]{Demonet}.

Felikson, Shapiro and Tumarkin established sign-coherence for orbifold
cluster algebras by comparing shear coordinates of laminations with those
on a surface \cite[Theorem~14.1]{FST}.
In 2012 Speyer and Thomas treated acyclic skew-symmetrizable initial matrices
\cite[Theorem~1.1]{ST}. They identified the \(c\)-vectors of a seed with
the classes of the objects of a noncrossing exceptional sequence in the
derived category of a hereditary category. Each such object is a module
or a module shifted by \(-1\); its class therefore has the appropriate
sign in the basis of simple classes. Fu gave another proof in the
skew-symmetric case using derived equivalences of Ginzburg dg algebras
\cite[Section~A.6]{Fu}.

In their 2014 preprint, Gross, Hacking, Keel and Kontsevich proved the conjecture for arbitrary
skew-symmetrizable integer exchange matrices using cluster scattering
diagrams \cite[Corollary~5.5]{GHKK}. In the family with principal
coefficients, the fibre over zero is a torus; the exchange identities on
this fibre yield the sign condition. They also obtained a separate
sign-coherence result for the degrees of the mutable variables:
it concerns \emph{rows} of the \(G\)-matrix
\cite[Theorem~5.11]{GHKK}, rather than columns of the \(C\)-matrix.

We give another proof in the full skew-symmetrizable setting.

\begin{theorem}\label{main}
Conjecture~\ref{conj:sign} holds.

Moreover, the \(C\)-matrix at every seed of a principal-coefficient pattern
is unimodular.
\end{theorem}

\subsection{Outline of the proof}
The proof uses the log-canonical Poisson structures studied by
Gekhtman, Shapiro and Vainshtein \cite{GSV}, and the connection between
sign-coherence and integrability studied by Berenstein, Greenstein and
Kazhdan \cite[Theorem~1.1 and Lemmas~2.2--2.3]{BGK}. We induct
simultaneously for all initial matrices on mutation length \(\ell\).
At length zero the bottom block is the identity. Signs at lengths
less than \(\ell\) give a monomial specialization of the endpoint
mutable variables at zero frozen coordinates. The specialized bracket
is zero, so log-canonicity forces the endpoint mutable variables to
Poisson commute before specialization.

For each frozen coordinate, a single Gauss weight isolates the last
term on that coordinate axis in every endpoint \(F\)-polynomial.
Poisson commutativity forces an integral two-row matrix of exposed
degrees to have rank at most one. This gives a common sign on a row
of \(G\) when one of the axis degrees is positive. When all the
degrees on the axis vanish, the Laurent property in one adjacent
seed gives the row sign instead. The arithmetic ingredients are
the Gauss valuation and the rank-loss estimate for a two-row integer
matrix from \cite[Sections~A.3--A.4]{OAI}; we prove the particular
forms used here. The rank test can also be performed directly over
\(\Q\).

These row signs first give column signs for \(C^{-1}\). The identity
relating \(C^{-1}\) to a \(C\)-matrix for the reversed word is the
second tropical duality of Nakanishi and Zelevinsky
\cite[Theorem~1.2, equation~(1.12)]{NZ}. We establish the portion of the
identity that uses only signs at lengths smaller than \(\ell\).
Applying the row calculation to the reversed word, initialized at
the negative of the terminal exchange matrix, then gives the signs of
\(C\) in the original word.

\section{Degrees and the compatible bracket}\label{setup}
\subsection{Mutation}
Let \(\ell\ge1\), and suppose that Theorem~\ref{main} holds for every initial matrix and every word of length less than \(\ell\). A vector has a sign if it is nonzero and its nonzero entries have a common sign, denoted by \(\sgn(v)\) for a vector \(v\). Fix a positive diagonal integer matrix \(D=\operatorname{diag}(d_1,\ldots,d_n)\) with \(DB\) skew-symmetric, where \(B=(b_{ij})\). A positive real symmetrizer can always be scaled to an integral one on each connected component: for adjacent indices \(i,j\) (that is, \(b_{ij}\ne0\)), the ratio \(d_i/d_j=-b_{ji}/b_{ij}\) is rational.
Use algebraically independent variables \(z=(x_1,\ldots,x_n,y_1,\ldots,y_n)\) over \(\Q\), with the \(y_i\) frozen. At a seed \(s\) write \(z_s=(X_1,\ldots,X_n,y_1,\ldots,y_n)\) and \(P_s=\binom{B_s}{C_s}\). Initially \(P_0=\binom B{I_n}\) and \(z_0=z\). For column vectors set \(z_s^u=\prod_h(z_s)_h^{u_h}\), and write \([a]_+=\max(a,0)\) for a scalar \(a\); apply this operation entrywise to vectors and matrices.

For a mutation at \(k\) taking \(s\) to \(s'\), put \(p=P_s e_k\). Only the coordinate \(X_k\) changes, by
\begin{equation}\label{exchange}
 X'_k=z_s^{-e_k+[-p]_+}+z_s^{-e_k+[p]_+}.
\end{equation}
Here \(e_k\) denotes the corresponding coordinate vector in either dimension. Writing \(P_s=(p_{ij})\), its mutation negates the \(k\)-th row and column and has other entries
\[
 p'_{ij}=p_{ij}+[-p_{ik}]_+p_{kj}+p_{ik}[p_{kj}]_+ .
\]
Indeed the extra terms equal \([p_{ik}]_+[p_{kj}]_+-[-p_{ik}]_+[-p_{kj}]_+\). This also shows that mutation commutes with negating the matrix and is involutive.

Let \(E\) be the identity of size \(2n\) with column \(k\) replaced by \(-e_k+[-p]_+\). For an \(n\times n\) matrix \(A\) of zero diagonal and \(\eta=\pm1\), let \(R_k(A,\eta)\) be the identity with row \(k\) replaced by
\[
              -e_k^{\tr}+[\eta e_k^{\tr} A]_+.
\]
Both matrices square to the identity: on the distinguished row or column the diagonal entry is \(-1\), and the other terms cancel on squaring. Set \(R=R_k(B_s,+1)\). For \(i,j\ne k\), the \((i,j)\)-entry of \(EP_sR\) is \(p_{ij}+[-p_{ik}]_+p_{kj}+p_{ik}[p_{kj}]_+\), since \(p_{kk}=0\). Row and column \(k\) are negated; entry \((k,k)\) stays zero. Thus
\begin{equation}\label{mut}
       P_{s'}=E P_s R,\qquad R^{\tr}(D,0)E=(D,0).
\end{equation}
For the second equality, \((D,0)E=R^{\tr}(D,0)\) follows from
\(d_j[-(B_s)_{jk}]_+=d_k[(B_s)_{kj}]_+\). In particular \(DB_{s'}=R^{\tr}DB_sR\) is skew-symmetric, so the same \(D\) works throughout. Both \(E\) and \(R\) are unimodular, so every \(P_s\) has full column rank.

If \(C_s e_k\) has sign \(\epsilon\), the bottom rows of the mutation rule give
\begin{equation}\label{signed}
                  C_{s'}=C_s R_k(B_s,\epsilon).
\end{equation}
For positive sign the term involving \([-p_{ik}]_+\) vanishes in each bottom row; for negative sign one uses \(-p_{kj}+[p_{kj}]_+=[-p_{kj}]_+\). Every pivot on a word of length at most \(\ell\) is taken at length less than \(\ell\). Hence every such endpoint has unimodular \(C\), even though its column signs at length \(\ell\) are still unknown.

The coefficient semifield is \(\operatorname{Trop}(y_1,\ldots,y_n)\):
its elements are Laurent monomials, with tropical addition taking the
coordinatewise minimum of their exponents.
The two coefficient monomials in \eqref{exchange} have nonnegative
exponents, and each generator \(y_i\) appears in the initial exchange in
direction \(i\). Thus the strengthened Laurent phenomenon
\cite[Proposition~11.2]{FZII} puts every cluster variable in
\(\Z[y_1,\ldots,y_n][X_1^{\pm1},\ldots,X_n^{\pm1}]\) for the mutable
coordinates of any seed.

\subsection{The zero fibre}
Let \(b_i=B e_i\). Give \(x_i\) degree \(e_i\) and \(y_i\) degree \(-b_i\) in \(\Z^n\). Let \(W_s\) be the matrix whose columns are the degrees of the coordinates of \(z_s\). The initial degree matrix is \(W_0=(I_n,-B)\), with \(W_0P_0=0\). Whenever \(W_s P_s=0\), the two monomials in \eqref{exchange} have equal degree because their exponent difference is \(p\). Thus \(W_{s'}=W_s E\), and
\(W_{s'}P_{s'}=W_sE^2P_sR=0\).
Writing \(W_t=(G,-B)\) at an endpoint \(t\) gives
\begin{equation}\label{GB}
           GB_t=BC,\qquad C=C_t.
\end{equation}
Write \(g_j=G e_j\) and \(g_{ij}=(G)_{ij}\). The columns \(g_j\) are the degrees of the terminal mutable variables, i.e. their \(g\)-vectors in the sense of \cite[Section 6]{FZ}.

\begin{lemma}\label{separation}
At every endpoint of length at most \(\ell\),
\[
       X_j=x^{g_j}F_j(\widehat y_1,\ldots,\widehat y_n),
       \qquad \widehat y_i=y_i x^{b_i},\qquad
       F_j\in\Z[y_1,\ldots,y_n],\quad F_j(0)=1.
\]
\end{lemma}
\begin{proof}
By the strengthened Laurent phenomenon, each mutable coordinate can
be evaluated at \(y=0\). In an exchange, the two frozen exponent vectors
are \([C_s e_k]_+\) and \([-C_s e_k]_+\). Exactly one is zero by the
shorter-length hypothesis. Inductively the frozen-free term is a Laurent
monomial of coefficient one at \(y=0\), and the old \(X_k\) also has such
a residue, so division gives another Laurent monomial of coefficient one.

The grading forces each term \(x^u y^a\) of \(X_j\) to satisfy
\(u-Ba=g_j\): the Laurent monomials are linearly independent and
\(X_j\) is homogeneous. Hence \(x^u y^a=x^{g_j}\widehat y^a\).
The frozen exponents \(a\) are nonnegative, so grouping these terms
gives \(F_j\in\Z[y_1,\ldots,y_n]\); the residue gives \(F_j(0)=1\).
\end{proof}

\subsection{Poisson compatibility}
Consider the log-canonical bracket of the type studied in \cite{GSV}:
\[
 \{z^u,z^v\}=u^{\tr}\Lambda v\,z^{u+v},\qquad
 \Lambda=\begin{pmatrix}0&-D\\ D&B^{\tr}D\end{pmatrix}.
\]
It is skew since \(B^{\tr}D=-DB\). Bilinearity in \(u,v\) gives the Leibniz rule. For \(a=u^{\tr}\Lambda v\), \(b=v^{\tr}\Lambda w\), and \(c=w^{\tr}\Lambda u\), the Jacobi coefficient is \(b(a-c)+c(b-a)+a(c-b)=0\). The bracket extends by the quotient rule to the rational function field.

The coordinates in each seed are log-canonical with a matrix \(\Lambda_s\) satisfying \(P_s^{\tr}\Lambda_s=(D,0)\). This holds initially by multiplication. In \eqref{exchange} the exponents differ by \(p\), and \(p^{\tr}\Lambda_s e_j=0\) for \(j\ne k\). Thus both summands have the same pairing with any unchanged coordinate. The new matrix is \(\Lambda_{s'}=E^{\tr}\Lambda_s E\), and
\[
 P_{s'}^{\tr}\Lambda_{s'}=R^{\tr}P_s^{\tr}\Lambda_s E
                         =R^{\tr}(D,0)E=(D,0)
\]
by \eqref{mut}.

\begin{proposition}\label{commute}
For every endpoint of length at most \(\ell\), all mutable coordinates Poisson commute. Moreover
\begin{equation}\label{compat}
 C^{\tr}DG=D,\qquad C^{-1}=D^{-1}G^{\tr}D,\qquad
 C^{\tr}DB C=DB_t.
\end{equation}
In particular \(G\) is unimodular.
\end{proposition}
\begin{proof}
The ideal generated by the \(y_i\) in \(\Q[x_1^{\pm1},\ldots,x_n^{\pm1},y_1,\ldots,y_n]\) is Poisson, and the induced bracket on the quotient is zero. By Lemma~\ref{separation}, reducing
\(\{X_j,X_h\}=(\Lambda_t)_{jh}X_jX_h\)
modulo this ideal gives \(0=(\Lambda_t)_{jh}x^{g_j+g_h}\). This proves commutativity. For
the mixed block, each term \(x^u y^a\) of \(X_j\) has \(u-Ba=g_j\), so
\[
 \{x^u y^a,y_i\}
 =-d_i\bigl(u_i-(Ba)_i\bigr)x^u y^a y_i
 =-d_i g_{ij}x^u y^a y_i.
\]
Summing gives the mixed block; the frozen block is unchanged. Thus
\[
 \Lambda_t=\begin{pmatrix}0&-G^{\tr}D\\ DG&B^{\tr}D\end{pmatrix}.
\]
The first block of \(P_t^{\tr}\Lambda_t=(D,0)\) yields \(C^{\tr}DG=D\). Transposition gives the inverse formula. Finally left multiply \eqref{GB} by \(C^{\tr}D\) to get the last equality. Unimodularity follows by taking determinants.
\end{proof}

\section{Arithmetic initial forms and row signs}\label{arith}

We use the following two elementary specializations of the arithmetic tensor comparison of \cite[\S A.3--A.4]{OAI}. We include their proofs. For a finite Laurent polynomial \(P=\sum_m c_m z^m\) over a field with the trivial valuation and a real weight vector \(r\), put \(\nu_r(P)=\min_{c_m\ne0} r\cdot m\), and let \(\operatorname{in}_r(P)\) be the sum of the terms of this minimum weight. Set \(\nu_r(0)=+\infty\). For nonzero \(P,Q\), the only contributions of weight \(\nu_r(P)+\nu_r(Q)\) in \(PQ\) are \(\operatorname{in}_r(P)\operatorname{in}_r(Q)\). This product is nonzero in a Laurent polynomial domain. It follows that \(\nu_r(PQ)=\nu_r(P)+\nu_r(Q)\), so the rule extends to fractions by subtraction; addition satisfies the defining minimum inequality. Only Laurent polynomials are used below.

For a \(2\times n\) integer matrix \(T\) of rational rank two, put \(s_p=2-\operatorname{rank}_{\mathbb F_p}(T\bmod p)\). For every nonzero two-column minor \(M\), one has \(p^{s_p}\mid M\): if \(s_p=1\) the determinant is zero modulo \(p\), and if \(s_p=2\) every entry is divisible by \(p\). Thus
\[
  \sum_p s_p\log p\ \le\ \log |M|\ \le\ 2\log\|T\|_{\mathrm F}.
\]
In the second inequality the absolute determinant is bounded by the product of the Euclidean column norms, each at most the Frobenius norm \(\|T\|_{\mathrm F}=(\sum_{a,j}T_{aj}^2)^{1/2}\). In particular, rank at most one modulo all but finitely many primes forces rational rank at most one: otherwise the sum would contain \(\log p\) for every prime outside a finite set.

Consider an endpoint of length \(\ell\) in the induction. By the shorter-length hypothesis and the preceding Laurent and Poisson calculations, \(X_j=x^{g_j}F_j(\widehat y)\), every \(F_j\) is a polynomial with constant coefficient one, and all \(X_j\) Poisson commute. Fix a frozen index \(i\). Assign weight zero to the initial mutable coordinates, weight \(-1\) to \(y_i\), and weight \(L\) to the other frozen coordinates, choosing an integer \(L\) larger than the \(i\)-th exponent of every term in every \(F_j\). If the frozen exponent vector \(a\) has a positive coordinate away from \(i\), its weight is \(-a_i+L\sum_{h\ne i}a_h>0\). On the \(i\)-axis the weights strictly decrease with the exponent, and the constant term is present. Therefore \(X_j\) has a unique initial monomial \(\lambda_j z^{m_j}\), where
\[
 m_j=(g_j,0)+r_j(b_i,e_i),\qquad
 r_j=\deg_{y_i}F_j(0,\dots,0,y_i,0,\dots,0)\ge 0,\qquad \lambda_j\ne0 .
\]
Here \(b_i\) is the \(i\)-th initial exchange column and \(e_i\) is the \(i\)-th coordinate vector. By the log-canonical monomial bracket, all pairs except the pair of initial monomials have strictly larger total weight, whether or not the coefficient of the smallest possible weight vanishes. Also \(\Lambda(b_i,e_i)=(-d_i e_i,0)\), and the upper-left block of \(\Lambda\) is zero. Consequently the coefficient of \(z^{m_j+m_k}\) at that weight equals
\[
 \lambda_j\lambda_k\,d_i (r_j g_{ik}-r_k g_{ij}).
\]
Let \(T\) be the integer matrix with columns
\(T_j=\lambda_j(g_{ij},r_j)^{\tr}\). The displayed coefficient is
\(-d_i\det(T_j,T_k)\). Since \(\{X_j,X_k\}=0\) over the integers, its
reduction modulo every prime is zero. Thus \(T\) has rank at most one
modulo every prime not dividing \(d_i\), even if some leading coefficients
vanish modulo that prime. The rank estimate gives the same bound over \(\Q\).

If some \(r_k>0\), the minors show \(g_{ij}=g_{ik}r_j/r_k\) for every \(j\), since all column scaling factors are nonzero. Hence the entire row of \(G\) has one weak sign. It remains to handle \(r_j=0\) for every \(j\). In that case setting all frozen coordinates but \(y_i\) to zero gives \(X_j=x^{g_j}\). Exchange the initial variable \(x_i\) with \(v\), so that
\[
 x_i=A_i/v,\qquad
 A_i=y_i\prod_{h\ne i}x_h^{[b_{hi}]_+}+\prod_{h\ne i}x_h^{[-b_{hi}]_+}.
\]
By the strengthened Laurent phenomenon in the adjacent seed,
\(X_j\) is polynomial in the other frozen coordinates with coefficients
in \(\Z[y_i][x_h^{\pm1}\ (h\ne i),v^{\pm1}]\).
Consequently its specialization at \(y_h=0\) for \(h\ne i\) belongs to
\(R_i=\Q[x_h^{\pm1}\ (h\ne i),v^{\pm1},y_i^{\pm1}]\).
But if \(g_{ij}<0\), the expression \(x^{g_j}\) after substitution is a Laurent unit divided by a positive power of \(A_i\). The two Laurent monomials in \(A_i\) have different \(y_i\)-exponents, so \(A_i\) is not a unit, including when \(b_i=0\). This contradiction gives \(g_{ij}\ge0\) for all \(j\).

Thus every row of \(G\) has one weak sign, and none is zero by Proposition~\ref{commute}. The inverse identity in \eqref{compat} shows that every column of \(C^{-1}\) has a sign. This conclusion applies to every word of length \(\ell\), including the reverse word of the original word, initialized at \(-B_t\), where \(t\) is the terminal seed of the original word.

\section{Changing the initial seed}\label{dual}
For a word from \(s\) to \(t\), let \(C(s,t)\) denote the bottom block obtained with initial data \(\binom{B_s}{I_n}\) at \(s\). Write \(C^-(t,s)\) for the block obtained on the reversed word with initial data \(\binom{-B_t}{I_n}\) at \(t\). In particular the principal matrices on this reverse word are the negatives of the original ones.

\begin{lemma}[Finite-length tropical duality]\label{inv}
Assume that the coefficient columns have a sign at every length smaller than \(\ell\) for every initial matrix. Then
\[
                        C^-(t,s)=C(s,t)^{-1}
\]
for every word of length at most \(\ell\).
\end{lemma}
\begin{proof}
We give the simultaneous induction of \cite[Section 3]{NZ}, keeping track of the lengths at which signs are used. Let \((I_r)\) be the asserted identity for length \(r\). For a word \(s\leadsto t\) of length \(r\), prepend one mutation \(s'\xrightarrow{k}s\). Let \((II_r)\) denote the formula
\begin{equation}\label{prepend}
 C(s',t)=R_k(-B_s,\delta)C(s,t),\qquad
 \delta=\sgn(C^-(t,s)e_k).
\end{equation}
We prove \((I_r)\) through \(r=\ell\), but \((II_r)\) only through \(r=\ell-1\). Both hold for \(r=0\); for the second use that row \(k\) of \(B_{s'}\) equals row \(k\) of \(-B_s\).

Suppose \((I_r)\) and \((II_r)\) hold with \(r<\ell\). By \eqref{signed}, appending the mutation \(s\to s'\) to the negative reverse word multiplies \(C^-(t,s)\) on the right by \(R_k(-B_s,\delta)\). Since this is the involution in \eqref{prepend}, the resulting matrix is \(C(s',t)^{-1}\), proving \((I_{r+1})\).

It remains to prove \((II_{r+1})\) only if \(r+1<\ell\). Extend at both ends:
\[
                s'\xrightarrow{k}s\leadsto t\xrightarrow{h}t'.
\]
Write \(U=C(s,t)\), \(V=C^-(t,s)=U^{-1}\),
\(L(\eta)=R_k(-B_s,\eta)\), \(R(\eta)=R_h(B_t,\eta)\), and put
\(\epsilon=\sgn(Ue_h)\), \(\delta=\sgn(Ve_k)\).
By \((II_r)\) on the original and on the negative reverse word, respectively,
\[
 C(s',t)=L(\delta)U,\qquad C^-(t',s)=R(\epsilon)V .
\]
The signs \(\epsilon'=\sgn(L(\delta)Ue_h)\) and
\(\delta'=\sgn(R(\epsilon)Ve_k)\) exist by the shorter-length hypothesis. Using \eqref{signed} at \(t\), it suffices to check
\begin{equation}\label{square}
                L(\delta)U R(\epsilon')=L(\delta')U R(\epsilon).
\end{equation}
If \(Ue_h\) is not on the \(k\)-axis, then \(Ve_k\) is not on the \(h\)-axis. Each left multiplication changes just one row, so each tested column retains a nonzero entry with its old sign. Then \(\epsilon'=\epsilon\), \(\delta'=\delta\).

Otherwise unimodularity gives \(Ue_h=\epsilon e_k\) and \(Ve_k=\epsilon e_h\). Hence \(\delta=\epsilon\) and \(\epsilon'=\delta'=-\epsilon\).
For the middle word, \eqref{compat} gives \(G^{\tr}=DVD^{-1}\), so \(G^{\tr}e_k=\epsilon(d_h/d_k)e_h\). The image of a coordinate vector under an integral unimodular matrix is primitive, whence \(d_h=d_k\). Taking row \(h\) of \(U^{\tr}DB_sU=DB_t\) now yields \(e_k^{\tr}B_sU=\epsilon e_h^{\tr} B_t\). Thus
\[
            e_ke_k^{\tr}B_s U=Ue_he_h^{\tr}B_t .
\]
This is exactly \eqref{square} after multiplication on the left by \(L(-\epsilon)\) and on the right by \(R(-\epsilon)\): directly from the rows,
\(L(-\epsilon)L(\epsilon)=I_n+\epsilon e_ke_k^{\tr}B_s\) and
\(R(\epsilon)R(-\epsilon)=I_n+\epsilon e_he_h^{\tr}B_t\).
This proves the two statements in the required ranges.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
By Section~\ref{arith} applied to the negative reverse word, every column of \(C^-(t,s)^{-1}\) has a sign. By Lemma~\ref{inv} this is \(C(s,t)\). This establishes the induction step and proves the result for every finite word.
\end{proof}

\subsection{The one-axis restrictions}
The proof also makes it possible to recover the whole polynomial on each frozen axis.
\begin{corollary}\label{axis}
For every seed, indices \(i,j\), and indeterminate \(T\),
\[
                   F_j(T e_i)=(1+T)^{[-g_{ij}]_+}.
\]
\end{corollary}
\begin{proof}
We induct on the mutation length. At the initial seed both sides equal one. At a mutation \(k\), write \(c=C_s e_k\), \(q=B_s e_k\), \(f_h=F_h(T e_i)\), and \(\epsilon=\sgn(c)\). Write \(f'_k\) and \(g'_{ik}\) for the corresponding quantities in the mutated seed. Setting all initial mutable variables to one and then restricting the exchange identity \(X'_k X_k=z_s^{[p]_+}+z_s^{[-p]_+}\) to this axis is legitimate by Lemma~\ref{separation} at all lengths.

First suppose \(c\) has a nonzero entry outside \(i\). Just the term having frozen exponent \([-\epsilon c]_+=0\) survives. Comparing degrees using that same term gives
\[
 f'_k f_k=\prod_h f_h^{[-\epsilon q_h]_+},\qquad
 g'_{ik}+g_{ik}=\sum_h[-\epsilon q_h]_+g_{ih}.
\]
Row \(i\) of \(G\) has a nonzero entry outside \(k\): otherwise \eqref{compat} would put \(C_s^{-1}e_i\) on the \(k\)-axis. That entry does not change. Since both rows have a sign by Section~\ref{arith}, they are in the same closed half-line coordinatewise. Thus the second equality still holds after applying \(u\mapsto[-u]_+\) to the individual entries. The first equality now proves the assertion for \(f'_k\).

If instead \(c=\epsilon e_i\), the only other possibility by unimodularity, \eqref{compat} gives \(C_s^{-1} e_i=\epsilon e_k\), hence \(G^{\tr} e_i=\epsilon(d_k/d_i)e_k\). The latter is primitive, so \(d_k=d_i\). The frozen-free term gives \(g'_{ik}=-\epsilon\), and all the \(f_h\) with \(h\ne k\) are one by induction. Both exchange terms now survive and \(f'_k f_k=1+T\). Since \(f_k=(1+T)^{[-\epsilon]_+}\) by induction, this gives \(f'_k=(1+T)^{[\epsilon]_+}\).
\end{proof}


\begin{thebibliography}{99}
\bibitem{BGK} A. Berenstein, J. Greenstein and D. Kazhdan,
\textit{Integrable clusters}, \arxivref{1412.0302}.
\bibitem{Demonet} L. Demonet, \textit{Mutations of group species with potentials and their representations: Applications to cluster algebras},
\arxivref{1003.5078}.
\bibitem{DWZ} H. Derksen, J. Weyman and A. Zelevinsky,
\textit{Quivers with potentials and their representations II: Applications to cluster algebras},
\arxivref{0904.0676}.
\bibitem{FST} A. Felikson, M. Shapiro and P. Tumarkin,
\textit{Cluster algebras and triangulated orbifolds}, \arxivref{1111.3449}.
\bibitem{FK} C. Fu and B. Keller,
\textit{On cluster algebras with coefficients and 2-Calabi--Yau categories},
\arxivref{0710.3152}.
\bibitem{Fu} C. Fu, \textit{\(C\)-vectors via \(\tau\)-tilting theory},
J. Algebra \textbf{473} (2017), 194--220, \arxivref{1404.4260}.
\bibitem{FZI} S. Fomin and A. Zelevinsky,
\textit{Cluster algebras I: Foundations}, J. Amer. Math. Soc. \textbf{15}
(2002), 497--529, \arxivref{math/0104151}.

\bibitem{FZII} S. Fomin and A. Zelevinsky,
\textit{Cluster algebras II: Finite type classification}, Invent. Math.
\textbf{154} (2003), 63--121, \arxivref{math/0208229}.

\bibitem{FZ} S. Fomin and A. Zelevinsky,
\textit{Cluster algebras IV: Coefficients}, \arxivref{math/0602259}.
\bibitem{GSV} M. Gekhtman, M. Shapiro and A. Vainshtein,
\textit{Cluster algebras and Poisson geometry}, \arxivref{math/0208033}.
\bibitem{GHKK} M. Gross, P. Hacking, S. Keel and M. Kontsevich,
\textit{Canonical bases for cluster algebras}, \arxivref{1411.1394}.
\bibitem{Nagao} K. Nagao, \textit{Donaldson--Thomas theory and cluster algebras},
\arxivref{1002.4884}.
\bibitem{NZ} T. Nakanishi and A. Zelevinsky,
\textit{On tropical dualities in cluster algebras}, \arxivref{1101.3736}.
\bibitem{OAI} OpenAI,
\textit{Simultaneous adelic comparison and arithmetic tensor geometry},
\href{https://github.com/openai/math/blob/main/preprints/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026/build/main.tex}{preprint of December 14, 2026}.
\bibitem{Plamondon} P.-G. Plamondon, \textit{Cluster algebras via cluster categories with infinite-dimensional morphism spaces},
\arxivref{1004.0830}.
\bibitem{Schiffler} R. Schiffler,
\textit{On cluster algebras arising from unpunctured surfaces II},
\arxivref{0809.2593}.
\bibitem{ST} D. Speyer and H. Thomas,
\textit{Acyclic cluster algebras revisited}, \arxivref{1203.0277}.

\end{thebibliography}
\end{document}